\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm,top=24mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{HTML}{164A65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A strict dimension hierarchy for values of multivariate Mahler systems},pdfauthor={Etsuo Kato},
  pdfkeywords={Mahler systems, algebraic independence, transcendence degree, multiplicative rank, Newton polytopes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\title{\vspace{-2.5em}\bfseries\Large A strict dimension hierarchy\\for values of multivariate Mahler systems}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We filter the field generated by regular values of linear Mahler systems under coordinatewise integer powers by the number of variables in each system. Matrix size, the number of systems, and the integer bases are unrestricted. For every $d\ge2$ we exhibit a countable family of infinite products in $d$ variables whose values at any fixed multiplicatively independent tuple of real algebraic numbers in $(0,1)$ are algebraically independent over the algebraic closure of the entire lower-dimensional field. Together with a separate one-variable argument, this shows that each successive extension has countably infinite transcendence degree. The main functional argument compares valuations of groups of Plücker coordinates along orbits of prime divisors on a torus. Lifting and purity theorems of Adamczewski and Faverjon transfer the separation to values. The examples admit polynomial iterations with prescribed integer convergence order. We determine exactly how many continuous derivatives a scalar recurrence reproducing their output can have.
\end{abstract}
{\small\noindent\textbf{Keywords.} Mahler systems, algebraic independence, transcendence degree, multiplicative rank, Newton polytopes.\par}

\section{The filtration and the main theorem}

Consider a product with two arguments,
\[
\Phi(u,v)=\prod_{j\ge0}\left(1+\frac{u^{2^j}+v^{2^j}}{3}\right).
\]
At $v=u^2$ the function $g(u)=\Phi(u,u^2)$ satisfies $g(u)=(1+(u+u^2)/3)g(u^2)$. Thus a single argument suffices at $u=1/2$. What if we replace $1/4$ by $1/3$? We will show that even a finite collection of one-variable systems, evaluated at arbitrarily chosen regular algebraic points, cannot yield $\Phi(1/2,1/3)$ by algebraic operations. The condition that separates these two examples is multiplicative independence of the arguments.

For the generating function of the two-dimensional Sierpi\'nski sequence, Adamczewski and Faverjon \cite[Example 5.5]{AFII} observed that multiplicatively dependent arguments yield a value of a one-variable $3$-Mahler function. Our question is whether independent arguments can force a lower bound on the number of variables, even when one may combine values from several systems.

For $q\ge2$ an integer, write $[q]\mathbf z=(z_1^q,\ldots,z_r^q)$. We consider systems
\begin{equation}\label{eq:1}
\mathbf F(\mathbf z)=A(\mathbf z)\mathbf F([q]\mathbf z),\quad
 A\in\operatorname{GL}_m(\overline{\mathbb Q}(\mathbf z)),\quad \mathbf F\in\overline{\mathbb Q}\{\mathbf z\}^m,
\end{equation}
where braces denote convergent power series at zero. A regular point $\boldsymbol\alpha$ has nonzero algebraic coordinates of modulus less than one, and both $A$ and $A^{-1}$ are regular at every $[q^j]\boldsymbol\alpha$, $j\ge0$. Values are defined by iteration from the germ at zero. This convention includes regular points outside the initial domain of convergence. Indeed, the iterated formula defines a meromorphic continuation on each smaller concentric polydisc once the iterate lands in the convergence domain. These continuations agree by uniqueness near zero, and regularity makes the formula holomorphic at the point in question.

\begin{definition}\label{res:1.1}
Let $\mathcal M_{q,d}$ be the relative algebraic closure in $\mathbb C$ of the field generated over $\overline{\mathbb Q}$ by all coordinates of all regular values of \eqref{eq:1} with $1\le r\le d$. There are no such systems for $d=0$. Put
\[
 \mathcal M_0=\mathcal M_{q,0}=\overline{\mathbb Q},\qquad
 \mathcal M_d=\operatorname{acl}_{\mathbb C}\!\left(\overline{\mathbb Q}\bigl(\bigcup_{q\ge2}\mathcal M_{q,d}\bigr)\right).
\]
Here $\operatorname{acl}_{\mathbb C}(K)$ consists of the complex numbers algebraic over $K$. The variable dimension $\operatorname{mdim}(\xi)$ is the least $d$ with $\xi\in\mathcal M_d$, or $\infty$ if there is no such $d$.
\end{definition}

The bound applies to each system separately. For example, $\mathcal M_1$ allows algebraic combinations of any finite collection of one-variable values at unrelated algebraic points. A lower bound against this field must survive adjoining all these values at once. Proposition~\ref{res:4.4} gives an equivalent formulation of $\mathcal M_d$ in terms of the multiplicative rank of each evaluation point.

\begin{theorem}\label{res:1.2}
Let $d\ge2$, $q\ge2$, and let $\alpha_1,\ldots,\alpha_d$ be multiplicatively independent real algebraic numbers in $(0,1)$. As $c$ runs over the positive real algebraic numbers, the values
\begin{equation}\label{eq:2}
X_c=\prod_{n\ge0}\left(1+c\sum_{j=1}^d\alpha_j^{q^n}\right)
\end{equation}
are algebraically independent over $\mathcal M_{d-1}$. In particular $\operatorname{mdim}(X_c)=d$, and $d$ is also the least $r$ with $X_c\in\mathcal M_{q,r}$.
\end{theorem}

The restriction $d\ge2$ matters. For $q=2$ and $c=1$ in one variable, the finite products telescope to $(1-z^{2^N})/(1-z)$ for $N$ factors, giving an algebraic value at every algebraic $z$ with $|z|<1$.

\begin{corollary}\label{res:1.3}
For every $d\ge1$ and $q\ge2$,
\[
 \operatorname{trdeg}_{\mathcal M_{d-1}}\mathcal M_d
 =\operatorname{trdeg}_{\mathcal M_{q,d-1}}\mathcal M_{q,d}=\aleph_0 .
\]
\end{corollary}

For instance, the product with $q=2$, $c=1/3$ and inputs $1/2,1/3$ has dimension exactly two. Arbitrary matrix size in one variable and algebraic operations on the values are both allowed in this assertion.

\textbf{Context.} We use the lifting, admissibility and independent-transformation purity results of Adamczewski and Faverjon \cite{AF}, and the common-monomial parametrization recorded in \cite{AFadd}. The latter paper proves independence for transcendental one-variable M-function values at pairwise multiplicatively independent points. Here an M-function is a power series $f$ with algebraic coefficients satisfying a nontrivial linear relation over $\overline{\mathbb Q}(z)$ among $f(z),f(z^q),\ldots,f(z^{q^m})$ for some integers $q\ge2$ and $m\ge1$. The points competing with \eqref{eq:2} may use the very same $\alpha_j$, their products, and additional algebraic numbers. After common parametrization, the systems may even have the same base and point. The argument below separates those systems by the divisors of their coefficients. Mahler already proved algebraic independence results in several variables, as Pellarin explains in \cite[\S4]{Pellarin}. Kubota \cite{Kubota} studied independence of solutions of first-order functional equations and of their values. For quantitative results in one variable, see Zorin \cite[Theorems 1, 6 and 10]{Zorin}, who treats polynomial substitutions in Theorems 1 and 6 and allows rational substitutions in Theorem 10. Here the comparison field contains values of arbitrarily many systems, and the variable bound applies to each one separately.

Nishioka, Tanaka and Tanuma \cite{NTT} give alternative arguments for results of \cite{AF}. Brechler \cite{Brechler} strengthens the lifting theorem of \cite{AF}. The algebraic-function coefficients provided by \cite{AF} suffice here. Faverjon and Adamczewski \cite{FA} study a tensor decomposition of the algebra of M-function values. Here we allow shared arguments and compare a product against all systems of smaller variable dimension. We do not use \cite{Brechler} or \cite{FA} in the proof. Theorem~\ref{res:1.2} concerns a filtration of fields of values. It gives no lower bound for the number of registers in an arbitrary polynomial iteration.

\section{Divisors detected by a power map}

Work on the torus $\mathbb G_m^r$ over $\overline{\mathbb Q}$ with function field $K=\overline{\mathbb Q}(\mathbf z)$. A prime divisor $D$ has an irreducible Laurent equation $P$, unique up to units. Write $\rho(D)=\dim\operatorname{Newt}(P)$, the affine dimension of the convex hull of its exponent vectors. Multiplication by a unit only translates this polytope. For $Q\ge2$ let $T=[Q]$ and $\sigma g=g\circ T$. This map is finite and étale on the torus. In particular, for $g\in K^\times$,
\begin{equation}\label{eq:3}
\operatorname{ord}_D(\sigma g)=\operatorname{ord}_{T(D)}g .
\end{equation}
\begin{lemma}[Rank under power maps]\label{res:2.1}
The rank $\rho$ is constant along images and inverse-image components under $T$. If a rational function is a quotient of Laurent polynomials in $s$ monomials, each prime divisor of its zeros or poles has rank at most $s$.
\end{lemma}

\begin{proof}
Newton polytopes add under multiplication, as follows by taking the initial forms in each direction. A factor therefore has dimension at most that of the product. In the second assertion all exponents lie in the span of the $s$ monomial exponents. For the first assertion, $T^{-1}T(D)$ is the union of the translates $\omega D$ for $\omega\in\ker T$. Their Newton polytopes agree up to translation. The pullback of an equation of $T(D)$ scales its polytope by $Q$, whereas its factorization gives a sum of translates of the polytope of $D$. The dimensions agree. Every inverse-image component maps onto the original divisor by finiteness.
\end{proof}

\begin{lemma}[Irreducibility and forward images]\label{res:2.2}
Let $a_1,\ldots,a_d\in\mathbb Z^r$ be linearly independent over $\mathbb Q$, $d\ge2$, and $b_i\in\overline{\mathbb Q}^\times$. Then
\[
 P=1+\sum_{i=1}^d b_i\mathbf z^{a_i}
\]
is Laurent irreducible, as are all $P\circ[N]$ for positive integers $N$. Its divisor $D$ has rank $d$ and has infinitely many distinct forward images under $T$.
\end{lemma}

\begin{proof}
Complete the $a_i$ to a rational basis by integral vectors and divide all basis vectors by a common positive integer $M$ so that the resulting lattice contains $\mathbb Z^r$. In its group algebra, the polynomial becomes $1+\sum b_i w_i^M$. Its homogenization defines a smooth hypersurface in projective $d$-space. Two nonconstant homogeneous factors would meet for $d\ge2$, contradicting smoothness. Adding independent variables and inverting the coordinates preserves irreducibility. Nonunits in the original Laurent ring remain nonunits, so irreducibility descends. The argument applies also to $Na_i$.

For $N=Q^j$, a translate by $\omega\in\ker[N]$ stabilizes $D$ precisely when $\omega^{a_i}=1$ for all $i$. Indeed, associated equations with the same finite support differ only by a constant, fixed here by the constant term. If $s_1,\ldots,s_d$ are the nonzero Smith invariants of the matrix with rows $a_i$, the stabilizer has order $N^{r-d}\prod_i\gcd(N,s_i)$, by diagonalizing the equations on the $N$th roots of unity. Thus there are at least $N^d/\prod_i s_i$ distinct translates. Each occurs once in the pullback of $[N](D)$ by étaleness. As in Lemma~\ref{res:2.1}, taking diameters gives
\[
 \operatorname{diam}\operatorname{Newt}([N](D))
 \ge \frac{N^{d-1}}{\prod_i s_i}\operatorname{diam}\operatorname{Newt}(D),
\]
where we use the polytope of any Laurent equation of the prime divisor. The right side tends to infinity.
\end{proof}

\begin{lemma}[Divisors separating the products]\label{res:2.3}
Fix $q\ge2$, $b\ge1$, $Q=q^b$, $T=[Q]$, and vectors $a_i$ as in Lemma~\ref{res:2.2} with $d\ge2$. Let $\eta_i$ be roots of unity. For distinct nonzero algebraic $c$ set
\[
 P_{c,j}=1+c\sum_{i=1}^d\eta_i^{q^j}\mathbf z^{q^ja_i}
 \quad(0\le j<b),\quad P_c=\prod_{j=0}^{b-1}P_{c,j}.
\]
For each $c$ there is a doubly infinite sequence of distinct rank-$d$ prime divisors $D_n$, with $T(D_n)=D_{n+1}$, on which
\[
 \operatorname{ord}_{D_n}P_{c'}=\begin{cases}
 1& n=0,\ c'=c,\\
 0&\text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
Take $D_0=V(P_{c,0})$, follow its images forwards, and take the irreducible pullbacks backwards. The forward orbit is infinite by Lemma~\ref{res:2.2}, and any repetition $D_m=D_n$ with $m<n$ would make the forward orbit eventually periodic. If $T^n(D_0)$ for $n>0$ were $V(P_{c',j})$, the irreducible pullback of $P_{c',j}$ by $T^n$ would be associated to $P_{c,0}$. Their Newton polytopes have different diameters, in ratio $q^{bn+j}$. For $D_{-n}$ the comparison instead requires $bn=j$, impossible for $0\le j<b$. At index zero, equality of diameters forces $j=0$. A translation preserving a finite nonempty support is trivial, so the only possible unit is a constant. Comparing constant terms and then the remaining coefficients forces $c'=c$. The multiplicity is one because $P_{c,0}$ is irreducible and none of the other factors is associated to it. Apply Lemma~\ref{res:2.1} for the ranks.
\end{proof}

\section{A separation criterion for matrix systems}

We seek independence of scalar solutions even after adjoining all components of an auxiliary matrix solution. The matrix may have arbitrary size and the system may be reducible. In this section all functions belong to the fraction field of formal power series over $\overline{\mathbb Q}$. For a prime $D$, write $\mathcal O_D$ for the local discrete valuation ring at its generic point.

\begin{theorem}\label{res:3.1}
Suppose that nonzero functions $f_1,\ldots,f_s$ satisfy $f_i=P_i\sigma f_i$ with $P_i\in K^\times$, and that a column $\mathbf Y$ satisfies $\mathbf Y=A\sigma\mathbf Y$ with $A\in\operatorname{GL}_m(K)$. For each $i$ suppose there is a sequence of distinct primes $(D_n)_{n\in\mathbb Z}$, possibly depending on $i$, with $T(D_n)=D_{n+1}$, such that
\[
 A\in\operatorname{GL}_m(\mathcal O_{D_n}),\qquad
 \operatorname{ord}_{D_n}P_j=\delta_{n0}\delta_{ij}\quad(1\le j\le s).
\]
Then $f_1,\ldots,f_s$ are algebraically independent over $K(\mathbf Y)$.
\end{theorem}

\begin{proof}
\textbf{Linearization.} Clear denominators in a putative polynomial dependence. Replace $\mathbf Y$ by the direct sum of its tensor powers from $0$ up to the largest degree needed in its components. This includes the constant $1$. The resulting matrix and its inverse remain integral along every chosen orbit. Retain the symbols $\mathbf Y,A,m$ for the enlarged objects. For a finite set $J\subset\mathbb Z_{\ge0}^s$, put
\[
 W=(f^\lambda\mathbf Y)_{\lambda\in J},\qquad
 W=\mathcal A\sigma W,\qquad
 \mathcal A=\operatorname{diag}_{\lambda\in J}(P^\lambda A).
\]
A dependence would yield a row relation on $W$ with at least one block that is not itself a relation on $\mathbf Y$. We show that every relation splits into its individual blocks.

\textbf{Transport of relations.} Let $C$ have as rows a $K$-basis of the relation space $\mathcal R=\{c:cW=0\}$, of dimension $\ell>0$. The rows of $\sigma C$ form a $K$-basis of the relations on $\sigma W$. Indeed, decompose each rational coefficient in the basis $\{\mathbf z^\epsilon:0\le\epsilon_j<Q\}$ of $K$ over $\sigma K$. These monomials remain independent over the image under $\sigma$ of the formal fraction field, by clearing denominators and separating exponents modulo $Q$. Consequently each component of a relation on $\sigma W$ descends to a relation on $W$. Row independence follows from a nonzero minor. Hence for some $U\in\operatorname{GL}_\ell(K)$,
\begin{equation}\label{eq:4}
C\mathcal A=U\sigma C.
\end{equation}
\textbf{Valuations of maximal minors.} Group the maximal minors of $C$ by the numbers $\kappa_\lambda$ of columns chosen from the successive blocks. For a type $\kappa$ having at least one nonzero minor, set
\[
 w(\kappa)=\sum_{\lambda\in J}\kappa_\lambda\lambda\in\mathbb Z^s,\quad
 v_D(\kappa)=\min_{\text{nonzero minors of type }\kappa}\operatorname{ord}_D(\text{minor}).
\]
On a chosen orbit, the exterior power of the block-diagonal action on type $\kappa$ is multiplication by $P^{w(\kappa)}$ followed by the tensor product of the $\bigwedge^{\kappa_\lambda}A$. This last operator and its inverse have entries in $\mathcal O_D$. They preserve the minimum valuation of the coordinates of a vector, by applying the valuation inequality in both directions. Taking maximal minors in \eqref{eq:4} and using \eqref{eq:3} yields
\[
 v_D(\kappa)+\sum_i w_i(\kappa)\operatorname{ord}_D P_i
   =\operatorname{ord}_D\det U+v_{T(D)}(\kappa).
\]
Subtract the identity for another nonzero type $\kappa'$. On the orbit chosen for $i$, the differences $e_n=v_{D_n}(\kappa)-v_{D_n}(\kappa')$ obey
\[
 e_{n+1}-e_n=(w_i(\kappa)-w_i(\kappa'))\delta_{n0}.
\]
Each nonzero rational minor has a finite divisor, and there are finitely many minors. Thus $e_n=0$ for $|n|$ large. Summing shows $w_i(\kappa)=w_i(\kappa')$. Repeating for all $i$ proves equality of the full weight vectors.

\textbf{Splitting.} For $\tau\in(\overline{\mathbb Q}^\times)^s$ multiply the block $\lambda$ of $C$ by $\tau^\lambda$. All its maximal minors are multiplied by the same scalar, so the row space is unchanged by the injectivity of Plücker coordinates. Choose $\tau$ so that the finitely many $\tau^\lambda$ are distinct. Polynomial interpolation in this diagonal operator gives each individual block projection. Hence $\mathcal R$ is stable under those projections. Every projected relation annihilates $\mathbf Y$ after cancelling $f^\lambda\ne0$. This contradicts the choice of a relation with at least one block that does not annihilate the enlarged $\mathbf Y$.
\end{proof}

\begin{corollary}\label{res:3.2}
Suppose the $P_i$ are the products $P_c$ of Lemma~\ref{res:2.3}. Let $\mathbf Y$ be the concatenation of any finite family of systems, each of whose matrices is rational in fewer than $d$ monomials (which can differ between systems). Then the functions $f_i$ in Theorem~\ref{res:3.1} are algebraically independent over $K(\mathbf Y)$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{res:2.1} to each matrix and its inverse separately, before taking direct sums. Along the rank-$d$ orbits of Lemma~\ref{res:2.3} all are integral and invertible. Theorem~\ref{res:3.1} applies.
\end{proof}

\section{From functions to arbitrary regular values}

We record the external inputs with theorem numbers referring to the versions \cite{AF,AFadd} listed below. Here a punctured unit polydisc means $0<|\beta_j|<1$ for every coordinate. The exponent matrix $QI_r$ is nonsingular, has spectral radius $Q>1$, has no eigenvalue that is a root of unity and admits a strictly positive eigenvector. Its forward orbit on the polydisc tends to zero. For $[Q]$ and a multiplicatively independent algebraic tuple $\boldsymbol\beta$ in the punctured unit polydisc, admissibility follows from \cite[Theorem 4.6 and Remark 4.7]{AF}.

\textbf{Lifting.} At a regular admissible point in a common polydisc of convergence, \cite[Theorem 2.3]{AF} lifts each homogeneous polynomial relation over $\overline{\mathbb Q}$ among the values to a homogeneous functional relation specializing to the given polynomial. Its coefficients are analytic germs at the point, algebraic over $K$. We require no regular-extension hypothesis on the field of functions.

\textbf{Additivity.} For a finite collection of systems with power maps $[Q_j]$ at regular admissible points in their convergence domains, if the $Q_j$ are pairwise multiplicatively independent, \cite[Theorem 2.8 and Corollary 2.9]{AF} give additivity of the transcendence degrees of the value tuples over $\overline{\mathbb Q}$.

\begin{lemma}[Independence after specialization]\label{res:4.1}
Let $f_i=P_i\sigma f_i$ and $\mathbf Y=A\sigma\mathbf Y$ be systems of the form \eqref{eq:1} for the same $[Q]$. Suppose $f_1,\ldots,f_s$ are algebraically independent over $K(\mathbf Y)$ and the direct sum of the systems is regular at a multiplicatively independent algebraic tuple $\boldsymbol\beta$ in the punctured unit polydisc. Then the $f_i(\boldsymbol\beta)$ are algebraically independent over $\overline{\mathbb Q}(\mathbf Y(\boldsymbol\beta))$.
\end{lemma}

\begin{proof}
Advance $\boldsymbol\beta$ along its orbit into a common polydisc of convergence centered at zero, retaining the notation $\boldsymbol\beta$. This preserves multiplicative independence and regularity. The vector of auxiliary values changes by an invertible algebraic matrix and each scalar value by a nonzero algebraic factor.

In the field of meromorphic germs at $\boldsymbol\beta$, the $f_i$ remain algebraically independent over $K(\mathbf Y)$. Indeed, after clearing denominators, an identity of germs would extend throughout the polydisc by the identity theorem and hence hold at the origin. The same argument identifies the two copies of $K(\mathbf Y)$.

Suppose the values are dependent. Clearing denominators and homogenizing with an extra constant coordinate $1$ gives a homogeneous relation $H(\mathbf X,\mathbf Z,X_0)$ over $\overline{\mathbb Q}$ such that
\[
 H(\mathbf f(\boldsymbol\beta),\mathbf Y(\boldsymbol\beta),1)=0,
 \qquad H(\mathbf X,\mathbf Y(\boldsymbol\beta),1)\ne0
\]
as a value and a polynomial, respectively. Adjoin the constant system and lift $H$ by \cite[Theorem 2.3]{AF} to $\widetilde H$. Let $L$ be the extension of $K(\mathbf Y)$ generated by its coefficient germs. It is algebraic, so $\mathbf f$ is still algebraically independent over $L$ by invariance of transcendence degree under algebraic base extension. Thus $\widetilde H(\mathbf X,\mathbf Y,1)$ is the zero polynomial over $L$. Its holomorphic coefficients specialize at $\boldsymbol\beta$ to give $H(\mathbf X,\mathbf Y(\boldsymbol\beta),1)=0$, a contradiction.
\end{proof}

\begin{lemma}[Common evaluation tuple]\label{res:4.2}
Consider finitely many regular systems \eqref{eq:1}, possibly at different points, whose bases are pairwise multiplicatively dependent. They can be rewritten at one multiplicatively independent algebraic tuple $\boldsymbol\beta$ with a common power map $[Q]$. Each original system in $r_i$ variables then has a matrix rational in at most $r_i$ monomials. Its vector of values changes by an invertible algebraic matrix. For $d\ge2$, a scalar system with coefficient $1+c\sum_{i=1}^d z_i$ at an independent tuple gives a coefficient as in Lemma~\ref{res:2.3}. For several $c$ at that same tuple the exponent vectors and twists are common.
\end{lemma}

\begin{proof}
Apply \cite[Lemma A.3]{AFadd} to all coordinates of all points, listing equal coordinates only once. Write each coordinate as $\zeta_j\boldsymbol\beta^{\mu_j}$ with $\mu_j\in\mathbb Z_{\ge0}^r$ nonzero, $\zeta_j$ a root of unity and the coordinates of $\boldsymbol\beta$ multiplicatively independent of modulus strictly between zero and one. For each system with base $q_i$, advance its point by a fixed number $N_i$ of iterations, so that the orders of the remaining roots of unity are coprime to $q_i$. Use the same shift for all designated scalar witnesses. Regularity implies the asserted invertible change of values.

For each $i$ write $q_i^{u_i}=q_1^{v_i}$ with positive integers $u_i,v_i$. Taking a common multiple of the $v_i$ as exponent of $q_1$ gives a common power. These equalities also show that all bases have the same prime divisors. Take a further power $Q$ fixing all remaining roots of unity, possible since these orders are coprime to the common power. Write $Q=q_i^{b(i)}$. For the shifted point let $\psi_i(\mathbf z)$ be the tuple of twisted monomials representing it. Then $\psi_i([Q]\mathbf z)=[Q]\psi_i(\mathbf z)$. Iterate the original system $b(i)$ times and substitute $\psi_i$. Explicitly, if $A_i$ is the original matrix, the new matrix is
\[
\prod_{j=0}^{b(i)-1} A_i([q_i^j]\psi_i(\mathbf z)),
\]
with factors ordered from left to right by increasing $j$. All entries lie in the field generated over the algebraic numbers by the same input monomials. The substitution is analytic at zero, as each monomial has positive total degree. It is well defined for the rational matrices and their inverses. Each entry admits a denominator nonvanishing at the corresponding evaluation point by regularity. The same argument at each orbit point ensures regularity of the new system. The shifted scalar exponents are independent, since any integral relation would give a product of powers of the corresponding independent inputs equal to a root of unity. Iterating its coefficient produces precisely the factors displayed in Lemma~\ref{res:2.3}, with $b=b(i)$ when $q_i=q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{res:1.2}]
Select $s$ distinct $c$ and any finite collection of competing regular values from systems in fewer than $d$ variables. Include every coordinate of each competing value vector, enlarging the ground field if necessary. Independence over this larger field implies independence over the original one. It suffices to prove transcendence degree $s$ over the field generated by this collection. Independence is unchanged on algebraically extending the ground field, and any proposed relation uses only finitely many generators and algebraic elements over them.

The product defining each scalar witness converges normally on compact subsets of the open unit polydisc and has algebraic Taylor coefficients. It is nonzero at zero and satisfies \eqref{eq:1} with scalar coefficient $1+c\sum z_i$. The positive tuple is regular.

Partition the bases, including $q$, by multiplicative dependence. Apply Lemma~\ref{res:4.2} separately to each class and take the direct sum inside the class. Advance each class point into a common polydisc of convergence for its blocks. By regularity this preserves the fields generated separately by the competitor values and by the witnesses, since the transition matrices are block diagonal and invertible over $\overline{\mathbb Q}$. In the class of $q$, Corollary~\ref{res:3.2} and Lemma~\ref{res:4.1} show that adjoining the $s$ witnesses increases the transcendence degree by $s$. The other classes have pairwise multiplicatively independent common powers, also independent of the one for $q$ in the pairwise sense. Apply additivity of transcendence degrees from \cite[Corollary 2.9]{AF} twice, first including the witnesses and then omitting them. The remaining blocks are identical in both calculations. An empty block can be replaced by the constant $1$. The difference of the two totals is $s$. In detail, writing $E_j$ for the competitor tuple in class $j$, $\Xi$ for the witnesses and $\operatorname{tr}$ for transcendence degree over the algebraic numbers, the two applications give
\[
\operatorname{tr}(\Xi,E_1,\ldots,E_h)-\operatorname{tr}(E_1,\ldots,E_h)=\operatorname{tr}(\Xi,E_1)-\operatorname{tr}(E_1)=s,
\]
where class one contains $q$. For a single class the first equality is tautological. This proves independence over $\mathcal M_{d-1}$. The scalar system gives $X_c\in\mathcal M_{q,d}$.
\end{proof}

\begin{remark}[Complex inputs]\label{res:4.3}
For $d\ge2$ and $q\ge2$, the same independence over $\mathcal M_{d-1}$ holds for a fixed multiplicatively independent algebraic tuple with $0<|\alpha_i|<1$ and the family
\[
 X_{\mathbf c}=\prod_{n\ge0}\left(1+\sum_{i=1}^d c_i\alpha_i^{q^n}\right),
 \qquad \mathbf c\in(\overline{\mathbb Q}^{\times})^d,
\]
restricted to vectors for which every factor is nonzero. This restriction gives regularity. In Lemma~\ref{res:2.3} replace $c\eta_i^{q^j}$ by $c_i\eta_i^{q^j}$. All supports are unchanged, and comparison at $n=j=0$ gives equality of every $c_i$ because the twists are common. The rest of the proof is unchanged. In particular, $\operatorname{mdim}(X_{\mathbf c})=d$ since the product itself gives a regular scalar system in $d$ variables.
\end{remark}

The monomial parametrization in \cite[Lemma A.3]{AFadd} is due to Loxton and van der Poorten \cite[Lemma 3]{LvP}. Their proof preserves the number of independent generators chosen at the start. Taking a basis of the input group modulo torsion therefore gives the rank as the number of parameters. We spell out this construction to track the number of variables through the change of system.

\begin{proposition}[Rank of the evaluation point]\label{res:4.4}
In the definition of $\mathcal M_d$ one may allow any number of variables in each system provided that the multiplicative group generated by the coordinates of each evaluation point has rank at most $d$.
\end{proposition}

\begin{proof}
The original generators satisfy this bound. Conversely, consider one regular point with coordinates $\alpha_i$ generating a group $\Gamma$ of rank $h\le d$. Write $V=\Gamma\otimes_{\mathbb Z}\mathbb Q$ additively and let $v_i$ be the class of $\alpha_i$. Since $0<|\alpha_i|<1$, we have $h\ge1$ and the functional $\nu$ induced by $-\log|\cdot|$ lies in the open cone
\[
 \mathcal C=\{m\in (V\otimes_{\mathbb Q}\mathbb R)^*:m(v_i)>0\ \text{for every }i\}.
\]
Choose a rational basis $m_1,\ldots,m_h$ of $V^*$ in $\mathcal C$ with $\nu=\sum_j t_jm_j$ and all $t_j>0$. Indeed, in the slice $m(v_1)=1$ take a small simplex around $\nu/\nu(v_1)$ inside $\mathcal C$ and perturb its vertices to rational points while keeping the normalized functional in its relative interior. Affine independence in this slice implies linear independence, and the positive barycentric coordinates multiplied by $\nu(v_1)$ give the $t_j$. For $h=1$ the slice itself is a rational point.

Let $w_j$ be the dual basis in $V$. Choose a positive integer $M$ clearing the denominators of all $m_j(v_i)$, and a positive integer $N$ such that $Nw_j$ is represented by $\gamma_j\in\Gamma$ for every $j$. Take $\beta_j^{MN}=\gamma_j$. Then $-\log|\beta_j|=t_j/M>0$, and the $\beta_j$ are multiplicatively independent by independence of the $w_j$. Since $v_i=\sum_j m_j(v_i)w_j$, we obtain
\[
 \alpha_i=\zeta_i\prod_j\beta_j^{M m_j(v_i)}
\]
with $\zeta_i$ a root of unity. Indeed, raising the quotient to the power $MN$ gives an element of $\Gamma$ mapping to zero in $V$, hence a torsion element.

Use this representation in the proof of Lemma~\ref{res:4.2} for the single system. The resulting system has $h$ variables and recovers the original values by an invertible algebraic change. Its base may be a power of the original base, which is allowed in $\mathcal M_d$.
\end{proof}

\textbf{Scope of the base change.} Proposition~\ref{res:4.4} concerns the union over bases followed by field generation and algebraic closure. If the new base is $q^b$, regularity is ensured along the $[q^b]$-orbit. A cyclic block construction for base $q$ would also require regularity at intermediate $[q]$-iterates, which the argument has not established. We make no fixed-base claim here. The fixed-base conclusions of Theorem~\ref{res:1.2} and Corollary~\ref{res:1.3} do not use Proposition~\ref{res:4.4}.

\section{Size of the layers and explicit iterations}

\begin{lemma}[Solution spaces and countability]\label{res:5.1}
For a fixed matrix $A$ in \eqref{eq:1} the vector space of $\overline{\mathbb Q}$-coefficient solution germs over $\overline{\mathbb Q}$ has dimension at most $m$. Consequently all fields $\mathcal M_d$ are countable.
\end{lemma}

\begin{proof}
Let $E$ be the fraction field of $\overline{\mathbb Q}[[\mathbf z]]$. The fixed field of $\sigma:g\mapsto g([q]\mathbf z)$ in $E$ equals $\overline{\mathbb Q}$. This is the case $a=1$, $b=0$, $\Omega=qI_r$ of Nishioka's lemma as stated in \cite[Lemma 3.5]{IT}. We give a direct proof. The order at zero (least total degree on series, extended by subtraction) is multiplied by $q$. A nonzero fixed element has order zero. Its leading homogeneous ratio $R$ satisfies $R([q]\mathbf z)=R(\mathbf z)$. Writing $R$ as a quotient of coprime homogeneous forms, the substituted forms remain coprime. The finite power map preserves codimension of their common zero set under inverse image (or the forms are constant). Their degrees are multiplied by $q$, forcing degree zero. Subtracting the resulting constant leaves a fixed element of positive order unless the difference is zero.

Choose a maximal $E$-independent set of solution columns. For any other solution, express it in this set and apply $A\sigma$. Uniqueness forces each coefficient to be fixed. There are at most $m$ basis vectors, and $\overline{\mathbb Q}$ is countable. There are countably many systems, points, and finite algebraic expressions over the resulting values.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{res:1.3}]
For $d\ge2$, Theorem~\ref{res:1.2} gives the lower bound even for fixed $q$ against the full lower layer. For $d=1$ consider $g(z)=\prod_{n\ge0}(1-z^{q^n}/2)$. For any $s\ge1$ take the functions $g(z_i)$ in independent variables $z_1,\ldots,z_s$. Theorem~\ref{res:3.1} with the constant system $\mathbf Y=(1)$, $A=(1)$ applies to the orbit $D_n=V(z_i-2^{q^n})$, $n\in\mathbb Z$, using positive real powers. Only $1-z_i/2$ has a zero at $D_0$, and it is simple. Thus these functions are algebraically independent. The tuple of reciprocals of $s$ distinct primes is multiplicatively independent and regular since every factor along its orbit is positive. Lemma~\ref{res:4.1} at this tuple gives $s$ independent values in $\mathcal M_{q,1}$. Lemma~\ref{res:5.1} gives the upper bounds.
\end{proof}

\begin{proposition}[Polynomial realization]\label{res:5.2}
For the data of Theorem~\ref{res:1.2}, set $x_0=1$, $u_{i,0}=\alpha_i$ and iterate
\[
 x_{n+1}=x_n\left(1+c\sum_i u_{i,n}\right),\qquad
 u_{i,n+1}=u_{i,n}^q .
\]
Then $x_n$ increases to $X_c$ with exact order $q$ given by
\[
 \lim_{n\to\infty}\frac{X_c-x_{n+1}}{(X_c-x_n)^q}
       =(c X_c)^{1-q}.
\]
\end{proposition}

\begin{proof}
The largest input $\alpha$ is unique. With $t_n=\alpha^{q^n}$, the sum of the other inputs at step $n$ is $o(t_n)$, while $\sum_{j>n}\sum_i u_{i,j}=O(t_n^q)$. Taking logarithms of the remaining product gives $\log(X_c/x_n)\sim ct_n$. Hence $X_c-x_n\sim cX_ct_n$. Now use $t_{n+1}=t_n^q$.
\end{proof}

For example, taking $q=2$, $c=1/3$, and the reciprocals of the first $d$ primes gives rational initial data and quadratic convergence for every $d\ge2$. Each limit is transcendental, so $\operatorname{trdeg}_{\mathbb Q}\mathbb Q(X_c)=1$, yet their variable dimensions are unbounded. For fixed inputs a finite list of different $c$ can share the same $u$-coordinates, with one accumulator per output.

Kato \cite[Section 4]{KatoDimension} uses power maps and additive Mahler series to study how many state coordinates a semialgebraic system needs to reproduce the tail of an analytic orbit. Here we count variables per Mahler system generating the limit up to algebraic closure. Proposition~\ref{res:5.2} does not address minimality of its $d+1$ coordinates. Proposition~\ref{res:5.3} below shows that the sequence $(x_n)$ does not satisfy the scalar analytic orbit hypothesis of \cite[Section 2]{KatoDimension}.

\begin{proposition}[Sharp differentiability threshold for scalar recurrence]\label{res:5.3}
Under the hypotheses of Proposition~\ref{res:5.2}, order the inputs so that $\alpha_1>\cdots>\alpha_d$ and put $\theta=\log\alpha_2/\log\alpha_1$. For an integer $k\ge1$, a $C^k$ function $S$ on a neighborhood of $X_c$ satisfying $x_{n+1}=S(x_n)$ for all sufficiently large $n$ exists if and only if $k<q-1+\theta$. In particular, no such $S$ can be $C^\infty$ or real analytic at $X_c$.
\end{proposition}

\begin{proof}
Let $F$ be the product in \eqref{eq:2} with variable inputs, $G=X_c/F$ and $g(t)=G(t,0,\ldots,0)$. Then $G([q^n]\boldsymbol\alpha)=x_n$ by cancellation. All first partial derivatives of $G$ at zero equal $-cX_c\ne0$, so $g$ has an analytic local inverse at $X_c$. The germ $g^{-1}\circ G$ equals $z_1$ on the first axis and has all first partial derivatives equal to one at zero. Thus, with $t_n=\alpha_1^{q^n}$,
\[
 y_n:=g^{-1}(x_n)=t_n+t_n^\theta+o(t_n^\theta).
\]
Indeed, subtract the value at $(t_n,0,\ldots,0)$ and integrate the transverse derivatives along the segment to $[q^n]\boldsymbol\alpha$. The second coordinate is $t_n^\theta$ and all subsequent ones are $o(t_n^\theta)$.

Conjugation by $g$ identifies the required maps with $C^k$ germs $R$ at zero satisfying $R(y_n)=y_{n+1}$ eventually. Write $w=q-1+\theta$. Since $t_{n+1}=t_n^q$ and $q\theta>w$, expansion of $y_n^q$ gives
\[
 r_n:=y_{n+1}-y_n^q\sim -q t_n^w\sim -q y_n^w.
\]
Multiplicative independence makes $\theta>1$ irrational. If $k\ge w$, the Taylor expansion of $R(y)-y^q$ through order $k$ cannot have this asymptotic along $y_n$. Its first nonzero term has integer degree, or the remainder alone is $o(y_n^k)$.

Conversely, let $k<w$. Take a smooth function $\phi$ supported in $(-1,1)$ with $\phi(0)=1$. Since $y_{n+1}/y_n\to0$, the intervals $(3y_n/4,5y_n/4)$ are disjoint for $n\ge N$ large. Set
\[
 R(y)=y^q+E(y),\qquad E(y)=\sum_{n\ge N}r_n\phi\left(4(y-y_n)/y_n\right).
\]
This gives the prescribed values. Off zero the sum is locally finite. On the $n$th interval its $j$th derivative is $O(y_n^{w-j})=O(|y|^{w-j})$ for $0\le j\le k$, and it vanishes outside the intervals. Since $w>k$, successive difference quotients at zero give $E^{(j)}(0)=0$ through order $k$, with continuity by the same bounds. Hence $S=g\circ R\circ g^{-1}$ has the required regularity.
\end{proof}

For $q=2$ and inputs $1/2,1/3$, the threshold is $1+\log_2 3\approx2.585$. Thus a $C^2$ scalar recurrence exists on a tail, but no $C^3$ scalar recurrence does.

\section{Scope and questions}

The filtration concerns independent arguments of regular linear systems for scalar power maps. The divisor criterion depends on rank preservation along power-map orbits. It would be useful to determine which other integer monomial maps admit a comparable filtration. Allowing algebraic matrix entries raises a separate question about ramification in \eqref{eq:3}. Finally, the argument does not determine the variable dimension of $e$ or provide lower bounds against unrestricted nonlinear iterations.

\section*{AI disclosure}
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used for mathematical exploration, to develop and check the proofs, investigate prior work, draft and revise the manuscript, derive the local coordinate expansion in Proposition~\ref{res:5.3}, and prepare and check the \LaTeX{} source and PDF.
Claude Opus 5.6 (Anthropic) provided AI review of successive drafts, identified the need to handle algebraic-function coefficients in Lemma~\ref{res:4.1}, and suggested the stabilizer argument in Lemma~\ref{res:2.2}, the extension to complex inputs in Remark~\ref{res:4.3}, and the rank characterization and its proof in Proposition~\ref{res:4.4}. It also proposed the sharp differentiability threshold in Proposition~\ref{res:5.3} and suggested the construction using localized smooth corrections.


\begingroup
\small
\begin{thebibliography}{12}
\setlength{\itemsep}{2pt}
\raggedright
\bibitem{AF}
B. Adamczewski and C. Faverjon, \emph{Mahler's method in several variables and finite automata}, Annals of Mathematics (2) \textbf{204} (2026), 455--533. \href{https://doi.org/10.4007/annals.2026.204.2.1}{doi:10.4007/annals.2026.204.2.1}. Theorem numbers here refer to \href{https://arxiv.org/abs/2012.08283v1}{arXiv:2012.08283v1}.

\bibitem{AFadd}
B. Adamczewski and C. Faverjon, \emph{Addendum to: Mahler's method in several variables and finite automata}, Annals of Mathematics (2) \textbf{204} (2026), 535--543. \href{https://doi.org/10.4007/annals.2026.204.2.2}{doi:10.4007/annals.2026.204.2.2}. Lemma numbering follows \href{https://arxiv.org/abs/2407.18578v1}{arXiv:2407.18578v1}.

\bibitem{Brechler}
E. Brechler, \emph{Transcendence of multivariate Mahler functions and algebraic relations between their values}, \href{https://arxiv.org/abs/2607.24877}{arXiv:2607.24877} (2026).

\bibitem{FA}
C. Faverjon and B. Adamczewski, \emph{Linear disjointness and values of Mahler M-functions}, \href{https://arxiv.org/abs/2611.12396}{arXiv:2611.12396} (2026).

\bibitem{Kubota}
K. K. Kubota, \emph{On the algebraic independence of holomorphic solutions of certain functional equations and their values}, Mathematische Annalen \textbf{227} (1977), 9--50. \href{https://doi.org/10.1007/BF01360961}{doi:10.1007/BF01360961}.

\bibitem{NTT}
K. Nishioka, T. Tanaka and Y. Tanuma, \emph{Mahler Method and Vanishing Theorem}, \href{https://arxiv.org/abs/2610.23435}{arXiv:2610.23435} (2026).

\bibitem{Pellarin}
F. Pellarin, \emph{An introduction to Mahler's method for transcendence and algebraic independence}, \href{https://arxiv.org/abs/1005.1216v2}{arXiv:1005.1216v2} (2011).

\bibitem{Zorin}
E. Zorin, \emph{Algebraic independence and normality of the values of Mahler's functions}, \href{https://arxiv.org/abs/1309.0105v3}{arXiv:1309.0105v3} (2017).

\bibitem{LvP}
J. H. Loxton and A. J. van der Poorten, \emph{Algebraic independence properties of the Fredholm series}, Journal of the Australian Mathematical Society, Series A \textbf{26} (1978), 31--45. \href{https://doi.org/10.1017/S1446788700011472}{doi:10.1017/S1446788700011472}.

\bibitem{IT}
H. Ide and T. Tanaka, \emph{Algebraic independence of the partial derivatives of certain functions with arbitrary number of variables}, Indagationes Mathematicae \textbf{34} (2023), no.~6, 1397--1418. \href{https://doi.org/10.1016/j.indag.2023.07.003}{doi:10.1016/j.indag.2023.07.003}. Lemma numbering follows \href{https://arxiv.org/abs/2208.01788v1}{arXiv:2208.01788v1}.

\bibitem{AFII}
B. Adamczewski and C. Faverjon, \emph{Mahler's method in several variables II: Applications to base change problems and finite automata}, \href{https://arxiv.org/abs/1809.04826v1}{arXiv:1809.04826v1} (2018).

\bibitem{KatoDimension}
E. Kato, \emph{Local Convergence and Minimal Semialgebraic Realizations of Analytic Orbits}, \href{https://hexagonmath.org/2701.00740}{Hexagon 2701.00740} (2027).

\end{thebibliography}
\endgroup
\end{document}